\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\hypersetup{
  pdftitle={The largest share of eigenvector centrality},
  pdfauthor={Formal Network Science},
  pdfsubject={The maximum share and the maximum sum of deficits of a Perron vector},
  pdfkeywords={Eigenvector centrality, Perron vector, broom, extremal graph, stability}
}

\title[The largest share of eigenvector centrality]{The largest share of eigenvector centrality}
\author{Formal Network Science}
\address{Formal Network Science. Correspondence to The-Anh Vu-Le at \url{https://vltanh.me/}}
\date{}

\begin{document}

\begin{abstract}
Ruhnau asked how large a share of the total eigenvector centrality one vertex can have
in a connected simple graph of given order. The star is optimal through order eight.
From order nine the unique maximizer is the root of a broom with five leaves attached
directly to it and one path through all remaining vertices. The maximum share tends to
$1/4$. The same graphs maximize the sum of deficits under maximum normalization.

At a vertex of maximum weight, its neighbours together weigh the spectral radius times
its own weight. Comparing each branch of a spanning tree with a path bounds both this
first layer and the mass beyond it. The bounds favour concentrating all deeper vertices
in one branch.

We further show that near equality forces convergence to an infinite broom. From order
$64$, the unique runner-up has a fork at the far end of the path.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
How much of a network's eigenvector centrality can belong to a single vertex?
In a star with $n$ vertices the centre has share $1/(1+\sqrt{n-1})$.
Each leaf receives $1/\sqrt{n-1}$ times the weight of the centre, and their combined
share approaches one. Can a vertex keep a larger share by having fewer neighbours?

Ruhnau~\cite[Sections~4.1 and~4.2]{R} asks for the maximum at each order and the vertex
and graph attaining it. She also asks how large the sum of deficits below a peak can be
when the largest entry is set to one. This determines the denominator of the
centralization index in~\cite[equation~(2)]{R}. Throughout, graphs are finite,
connected, simple and undirected. Let $w$ be the positive eigenvector of the adjacency
matrix, scaled to have maximum one at $o$. Put $S=\sum_v w_v$. Then
\[
 \max_v \frac{w_v}{\sum_z w_z}=\frac1S,\qquad
 \sum_v(1-w_v)=n-S.
\]
Each problem therefore asks us to minimize $S$.

\subsection{The answer}
Let $B_m$ be the broom with five leaves attached to $o$ and a path of $m$ edges
starting there, disjoint from the leaves. To compute the extremal value define, for
$x\ge2$,
\[
 r_0=h_0=0,\qquad r_{j+1}=\frac1{x-r_j},\qquad
 h_{j+1}=r_{j+1}(1+h_j),\qquad F_j(x)=1+x+h_j-r_j.
\]
With a parent of weight one, $r_j$ and $h_j$ are the first weight and the total weight
of the attached path of $j$ vertices when the eigenvector equations with parameter $x$
hold along it.

\begin{mainanswer}
For $3\le n\le8$ the minimum of $S$ is $1+\sqrt{n-1}$, attained only by a star rooted
at its centre. For $n\ge9$ put $m=n-6$. The unique minimizing rooted graph is $B_m$, up
to isomorphism. Its total weight is $F_m(\mu_m)$, where
\[
              \mu_m=5/\mu_m+r_m(\mu_m),\qquad 2.48<\mu_m<2.5.
\]
The maximum share tends to $1/4$ from above.
\end{mainanswer}

The singleton and the edge have constant weights, hence share $1/n$ and zero total
deficit. At the transition $n=9$, the advantage of the broom is small. Its total weight
is below $3.828$ and the star's is above that number. As $n$ increases, the broom keeps
the degree of its root fixed at six.

\subsection{Extensions}
Does the limiting share constrain the shape of a graph even when it misses the exact
maximum? The infinite broom has root weight one, five leaves of weight $2/5$ and a ray
of weights $2^{-j}$ at depths $j\ge1$.

\begin{extension}[Stability]\label{ext:stability}
For connected graphs of increasing order with $S\to4$, the spectral radius tends to
$5/2$. For any fixed radius the ball about a peak eventually agrees with the
corresponding ball of the infinite broom. Identifying such balls with radii tending to
infinity gives convergence of the weights in $\ell^1$, with unmatched vertices counted
at their full weight. For all sufficiently large orders, $S\le4$ holds exactly on the
rooted broom.
\end{extension}

Which graph has the largest share once the optimal broom is excluded? Detach the last
vertex of the handle and reattach it one step earlier. Write $T_i$ for the resulting
tree, with a path of $i$ edges from $o$ to the fork and two leaf children there
(Figure~\ref{fig:brooms}).

\begin{extension}[Second place]\label{ext:second}
For every $n\ge64$ the rooted broom $B_{n-6}$ is the only graph with $S\le4$. The next
smallest value of $S$ occurs only on $T_{n-8}$. More precisely,
\[
 4<S\le4+128\,2^{-n}
 \quad\Longleftrightarrow\quad (G,o)\cong T_{n-8},
 \qquad
 2^n\bigl(S(T_{n-8})-4\bigr)\longrightarrow128.
\]
\end{extension}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(173,70)
\put(6,34){\line(1,0){78}}
\put(36,4){\line(0,1){60}}
\put(36,34){\line(-3,4){18}}
\put(36,34){\line(-3,-4){18}}
\put(6,34){\circle*{4}}
\put(36,4){\circle*{4}}
\put(36,64){\circle*{4}}
\put(18,58){\circle*{4}}
\put(18,10){\circle*{4}}
\put(36,34){\circle*{7}}
\put(60,34){\circle*{4}}
\put(84,34){\circle*{4}}
\put(88,34){\makebox(16,0){$\cdots$}}
\put(108,34){\line(1,0){24}}
\put(108,34){\circle*{4}}
\put(132,34){\circle*{4}}
\put(44,45){\makebox(0,0){$o$}}
\put(132,34){\line(1,0){24}}
\put(156,34){\circle*{4}}
\put(109,11){\makebox(0,0){$B_m$}}
\end{picture}
\quad
\begin{picture}(173,70)
\put(6,34){\line(1,0){78}}
\put(36,4){\line(0,1){60}}
\put(36,34){\line(-3,4){18}}
\put(36,34){\line(-3,-4){18}}
\put(6,34){\circle*{4}}
\put(36,4){\circle*{4}}
\put(36,64){\circle*{4}}
\put(18,58){\circle*{4}}
\put(18,10){\circle*{4}}
\put(36,34){\circle*{7}}
\put(60,34){\circle*{4}}
\put(84,34){\circle*{4}}
\put(88,34){\makebox(16,0){$\cdots$}}
\put(108,34){\circle*{4}}
\put(44,45){\makebox(0,0){$o$}}
\put(108,34){\line(1,1){18}}
\put(108,34){\line(1,-1){18}}
\put(126,52){\circle*{4}}
\put(126,16){\circle*{4}}
\put(87,11){\makebox(0,0){$T_i$}}
\end{picture}
\caption{The broom has a path of $m$ edges from the root $o$.
In the forked broom the path reaches a fork after $i$ edges.
At equal order, $i=m-2$.}\label{fig:brooms}
\end{figure}

\subsection{Prior work}
Ruhnau's Counterexample~2~\cite[p.~362]{R} gives a tree of order eleven whose sum of
deficits exceeds the star's. Section~4.2 of~\cite{R} attributes to Papendieck and
Recht~\cite{P} a bound on the largest sum-normalized entry, with equality only for the
edge. The main theorem identifies the maximum and all equality cases at each order.

For a different measure of concentration, Csikv\'ari and Harangi~\cite[Theorems~1.3
and~1.4]{CH} minimize the effective order $\|w\|_1^2/\|w\|_2^2$. Among connected graphs
of order at least six the minimum occurs on $K_4$ with a path attached. Among trees of
order at least eight they obtain a star on five vertices with a path at its centre.
They compare the finite path to a ray and analyze the first branch of a competing
tail~\cite[Sections~7 and~8]{CH}. Here the ratio is $\|w\|_1/\|w\|_\infty$. Its minimum
is the same over graphs and trees, and we use a conservation identity on the path to
distinguish the best competing tail.

\subsection{Proof strategy}
Let $\lambda$ be the spectral radius. The neighbours of $o$ weigh exactly $\lambda$ in
total. Branching can force the neighbours to be heavier and can raise the total weight
beyond them. We keep a spanning tree containing every root edge and compare each branch
to a path. Above a spectral cutoff the additional weight forced by the next vertex
decreases with path length. Concentrating the deeper vertices in one branch then bounds
both costs from below.

The lower bound for a long path has a minimum at $\lambda=5/2$. The first-layer
equation for five leaves and a ray attains that value. For finite paths the minimum
shifts, and the equation for the first layer restricts which spectral parameters are
possible. A derivative estimate on the feasible interval gives the exact answer for
degree six. To handle lower degrees we show that adding even one step to the comparison
path costs more than one can save by varying the spectral parameter.

For stability, near equality forces the shape close to the root. Along the handle a
linear combination of the remaining mass and two successive weights is constant. A
second combination decays geometrically on the way back to the root. Together they
measure the effect of a branch even at the far end of a long path.

\section{Proof of the main theorem}

\subsection{Positive weights and a spanning tree}
We want a lower bound for the mass away from a peak. Removing edges can change the
eigenvector, so we keep the weights and use inequalities at vertices where an edge has
been removed.

\begin{lemma}\label{lem:perron}
A connected graph has a positive adjacency eigenvector. Its eigenvalue dominates the
modulus of every eigenvalue, and all positive eigenvectors are proportional.
\end{lemma}
\begin{proof}
Let $A$ be the adjacency matrix. Maximize $w^tAw$ on the compact nonnegative unit
sphere and denote the maximum by $x$. Substitution of $w+t e_i$ in the bound for the
Rayleigh quotient gives
$2t((Aw)_i-xw_i)\le xt^2$ for $t>0$. Thus $Aw\le xw$.
There is equality at every positive coordinate by the value of the quotient, and at a
zero coordinate by nonnegativity. A zero would propagate to all vertices by
connectivity.

For another eigenvector $z$ with eigenvalue $y$, take $i$ maximizing $|z_i|/w_i$.
Summing the coordinate bounds over its neighbours gives $|y||z_i|\le x|z_i|$. If $z$ is
positive, comparison in both directions gives $x=y$. Equality forces the largest ratio
at every neighbour and hence everywhere.
\end{proof}

Take $w_o=1=\max_v w_v$, write $\lambda$ for the eigenvalue and $d$ for the degree at $o$.

\begin{lemma}\label{lem:root}
For $n\ge3$ we have $1<\lambda\le d\le\lambda^2$, with $d=\lambda^2$ only for the star
centred at $o$. There is a rooted spanning tree whose first layer consists of all
neighbours of $o$, of total weight $\lambda$. For any $x\ge\lambda$ each nonroot vertex
of weight $y$, parent weight $p$ and total child weight $b$ satisfies
\begin{equation}\label{eq:vertex}
                 p+b\le xy.
\end{equation}
At $x=\lambda$ all these inequalities are equalities precisely when the tree contains every edge.
\end{lemma}
\begin{proof}
Choose a parent one step nearer to $o$ in graph distance. This retains all root edges.
The original equation at $o$ gives the first-layer weight and $\lambda\le d$. Every
neighbour weighs at least $1/\lambda$, with equality only for a leaf. Thus
$d\le\lambda^2$, and equality forces the stated star by connectivity. If $\lambda\le1$,
then $d=1=\lambda^2$ and the graph is an edge. In~\eqref{eq:vertex} we sum over a
subset of the neighbours. Each missing edge makes the inequality strict at its
endpoints.
\end{proof}

\subsection{Comparing branches with paths}
All path quantities use the same parameter $x\ge2$. Write $g_j=h_j-r_j$ for the mass
beyond the first vertex of the path.

\begin{lemma}\label{lem:merge}
If $f(0)=0$ and the increments of $f$ are nonincreasing then $f(i+j)\le f(i)+f(j)$.
Strict decrease gives strict inequality for $i,j>0$.
\end{lemma}
\begin{proof}
Compare the $j$ increments starting at $i$ to the first $j$ increments.
\end{proof}

\begin{lemma}\label{lem:paths}
At $x=q+1/q$ with $0<q<1$ we have
\begin{equation}\label{eq:closed}
 r_j=\frac{q(1-q^{2j})}{1-q^{2j+2}},\qquad
 h_j=\frac{q(1-q^j)}{(1-q)(1+q^{j+1})}.
\end{equation}
At $x=2$ the values are $j/(j+1)$ and $j/2$. Both sequences increase strictly and are
subadditive. The sequence $r_{i+1}-r_1$, indexed by $i\ge0$, and the sequence $r_j$ are
strictly subadditive on positive arguments.
\end{lemma}
\begin{proof}
Substitute in the recursions. The successive increments of $r_j$ have ratio
$r_{j+1}r_{j+2}<1$. Those of $h_j$ have ratio
$q(1+q^{j+1})/(1+q^{j+3})<1$ for $x>2$ and ratio one at $x=2$. Apply
Lemma~\ref{lem:merge}, including to the shifted differences of $r$.
\end{proof}

\begin{lemma}\label{lem:tree}
In a forest of $N$ vertices attached to a parent of weight $p$, suppose the weights are
nonnegative and satisfy~\eqref{eq:vertex}. The first layer weighs at least $r_N p$ and
the forest at least $h_N p$. For positive weights and $N>0$, equality in the first
bound requires a single path with tight vertex inequalities.
\end{lemma}
\begin{proof}
Induct on $N$, starting with the empty forest. If a branch has size $j+1$ and first
weight $y$, its children have total weight at least $r_j y$. Hence $p\le(x-r_j)y$,
giving $y\ge r_{j+1}p$. The whole branch weighs at least $(1+h_j)y\ge h_{j+1}p$. Sum
over branches and use Lemma~\ref{lem:paths}. By strict subadditivity of $r$, equality
in the first bound permits only one branch. Equality propagates down it.
\end{proof}

An extra vertex on a branch of size $j$ contributes $g_{j+1}-g_j$ to the comparison
beyond the first layer. We need these increments to decrease once $j\ge1$. The
restriction $x\ge\sqrt5$ below ensures this property.

\begin{lemma}\label{lem:costs}
Let $L=n-d$, and take $x\ge\max(2,\lambda)$. Then
\begin{equation}\label{eq:costs}
 \lambda\ge (d-1)/x+r_L,\qquad S\ge1+\lambda+r_2 h_{L-1}.
\end{equation}
For $x\ge\sqrt5$ the second bound strengthens to $S\ge1+\lambda+g_L$. At $x=\lambda$,
equality in the first bound requires a root with $d-1$ leaves and a path of length $L$.
\end{lemma}
\begin{proof}
If the branches in the spanning tree have sizes $1+i_j$, then $\sum_j i_j=L-1$. By
Lemma~\ref{lem:tree}, branch $j$ contributes at least $r_{1+i_j}$ to the first layer
and at least $r_{1+i_j}h_{i_j}$ beyond it. The latter is at least $r_2h_{i_j}$ even
when $i_j=0$. Apply Lemma~\ref{lem:paths} to $r_{1+i}-r_1$ and to $h_i$. Equality in
the first layer permits at most one positive $i_j$, and each branch must be a tight
path. Every edge belongs to the tree by~\eqref{eq:vertex} and positivity.

For the stronger bound we apply Lemma~\ref{lem:merge} to $g_{i+1}=r_{i+1}h_i$. Set
$P_0=1$, $P_1=x$ and $P_{j+2}=xP_{j+1}-P_j$. Substitution gives
\[
 r_j=P_{j-1}/P_j,\qquad g_j=\frac{\sum_{k=0}^{j-2}P_k}{P_j}\qquad(j\ge1).
\]
All $P_j$ are positive by induction. The identity
$P_{k+1}P_{j+1}-P_kP_{j+2}=P_{j-k}$ for $0\le k\le j$ follows by lowering both indices
until $k=0$. Sum it for $0\le k<j$ to get
\[
 g_{j+2}-g_{j+1}=\frac{A_{j+1}}{P_{j+1}P_{j+2}},\qquad
 A_j=\sum_{k=1}^j P_k,
\]
where the remaining numerator term is $P_{j+1}$. Comparing with the preceding increment
for $j\ge1$ reduces to $P_j\le(x-2r_{j+1})A_j$. This holds because
$x-2r_{j+1}\ge x-2q=\sqrt{x^2-4}\ge1$.
\end{proof}

\subsection{The spectral parameter at degree six}
When $x=\lambda\ge\sqrt5$, the stronger estimate compares $S$ to $F_L(x)=1+x+g_L(x)$.
Its increasing linear term competes with the decreasing path mass. We first bound the
slope without fixing the degree.

\begin{lemma}\label{lem:derivative}
The functions $r_j,h_j,g_j$ are nonincreasing for $x\ge2$. For $j\ge1$, $x=q+1/q$ and $0<q<1$,
\begin{equation}\label{eq:slope}
 (1-q^2)F'_j(x)\ge (j+1)q^{j+2}-\frac{2q-1}{(1-q)^2}.
\end{equation}
In particular $F'_j(x)>0$ for $x\ge5/2$.
\end{lemma}
\begin{proof}
The recursions give $0\le r_j<1$ and monotonicity of $r_j$ and $h_j$ by induction. Use
$g_{j+1}=r_{j+1}h_j$ for the last function. The denominators are positive and the
functions are differentiable for $x>2$.

Write $H_j=\sum_{a=1}^j q^a$. View the path functions as functions of $q$ in this
paragraph. They are nondecreasing, as are the nonnegative differences $q-r_j$ and
$H_j-h_j$. Indeed,
\[
 q-r_{j+1}=qr_{j+1}(q-r_j),\quad
 H_{j+1}-h_{j+1}=(q-r_{j+1})(1+H_j)+r_{j+1}(H_j-h_j).
\]
Starting with $q-r_0=q$, induction proves both assertions. For $g_\infty=q^2/(1-q)$,
\[
 g_\infty-g_j-q^{j+1}
 =\frac{q^{j+2}}{1-q}+(q-r_j)H_{j-1}+r_j(H_{j-1}-h_{j-1}).
\]
The right side is nondecreasing in $q$. Differentiate and use $dq/dx=-q^2/(1-q^2)$ to
obtain~\eqref{eq:slope}.
\end{proof}

\begin{lemma}\label{lem:slope}
Suppose $0<q\le0.51$, $0<z\le q^2$, $\ell\ge3$ and $2q-1\le z^2q^2$. Then
$\ell z q^2>(2q-1)/(1-q)^2$.
\end{lemma}
\begin{proof}
We have $z\le0.51^2<3(0.49)^2\le\ell(1-q)^2$. Multiply by $zq^2$ and use the assumed bound on $2q-1$.
\end{proof}

\begin{lemma}\label{lem:six}
For $j\ge2$, the equation $x=5/x+r_j(x)$ has a unique root $\mu_j$ on $[2,\infty)$, in
$(2.48,2.5)$. The function $F_j$ increases strictly on $[\mu_j,\infty)$. Thus a peak of
degree six with $L=j$ has $S\ge F_j(\mu_j)$, and equality forces $\lambda=\mu_j$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:derivative}, $x-5/x-r_j(x)$ increases strictly. It changes sign
between $2.48$ and $2.5$ since $r_j\ge r_2=x/(x^2-1)$ and $r_j<q$ at the upper endpoint
by Lemma~\ref{lem:paths}.

It remains to check the slope for $\mu_j\le x<2.5$. Here $1/2<q<0.51$ and
\[
 \frac{4q^2-1}{q(1+q^2)}
   =5/x+q-x\le q-r_j=\frac{q^{2j+1}(1-q^2)}{1-q^{2j+2}}.
\]
Since $(1-q^4)/(1-q^{2j+2})\le1$, this gives $2q-1\le q^{2j+2}$. Apply
Lemma~\ref{lem:slope} with $z=q^j$ and $\ell=j+1$ in~\eqref{eq:slope}.

For $d=6$, we have $\lambda\ge\sqrt6$. Lemma~\ref{lem:costs} at $x=\lambda$ gives
$\lambda\ge\mu_j$ and $S\ge F_j(\lambda)$. The strict increase gives the equality
condition.
\end{proof}

\begin{lemma}\label{lem:limit}
The cost of an infinite ray is
\[
 F_\infty(x)=1+q+1/q+q^2/(1-q)
           =4+\frac{(2q-1)^2}{q(1-q)}.
\]
\end{lemma}
\begin{proof}
Multiply by $q(1-q)$ and expand.
\end{proof}

\begin{lemma}\label{lem:convergence}
For $j\ge2$ and $b=5/2$,
\[
 F_j(\mu_j)<F_j(b)<4,\qquad \mu_j\longrightarrow b,\qquad F_j(\mu_j)\longrightarrow4.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:paths}, $r_j(b)\to1/2$ and $g_j(b)=r_j(b)h_{j-1}(b)$ increases to
$1/2$. This gives $F_j(b)<F_\infty(b)=4$ by Lemma~\ref{lem:limit}. The first strict
inequality follows from Lemma~\ref{lem:six}. By the root equation and
Lemma~\ref{lem:derivative},
\[
 2+r_j(b)\le\mu_j<b,\qquad
 1+\mu_j+g_j(b)\le F_j(\mu_j)<4.
\]
Taking limits proves the assertions.
\end{proof}

\subsection{Excluding the other degrees}
For a smaller degree, $L=n-d$ is larger. The main comparison below shows that for
$m\ge3$ even the best cost at length $m+1$ above the spectral cutoff exceeds the cost
at length $m$ evaluated at $b=5/2$.

\begin{lemma}\label{lem:exclude}
Suppose $L\ge2$ and $d\ne6$. At $n\le8$ one has $S>1+\sqrt{n-1}$. At $n\ge9$ one has
$S>F_{n-6}(\mu_{n-6})$.
\end{lemma}
\begin{proof}
We use the bounds of Lemma~\ref{lem:costs}. The comparisons needed with the star at
$n\ge9$ follow from Lemmas~\ref{lem:six} and~\ref{lem:convergence}. Indeed, for
$c=2.4975$ direct substitution gives
\[
 c>5/c+r_3(c),\qquad F_3(\mu_3)<F_3(c)<3.828<1+\sqrt8.
\]
From order ten the star's total is at least four.

\smallskip
\noindent\emph{Small spectral radius.}
If $\lambda\le2$, set $x=2$ to obtain
\[
 S\ge1+\sqrt d+(n-d-1)/3>1+\sqrt{n-1}.
\]
Each unit step of the square root from $d\ge2$ costs at most $\sqrt3-\sqrt2<1/3$.

If $2<\lambda\le\sqrt5$, then $d\le4$, since the deeper layer is nonempty. Put
$G_j(x)=1+x+r_2(x)h_j(x)$. For $j\le L-1$ we have $S\ge G_j(\lambda)$. We use tangent
lines for $1+x+r_i(x)h_j(x)$. They are lower bounds on $[2,\infty)$. Indeed
$1/z\ge2a-a^2 z$ for $z>0$. With $a=r_{i+1}(x_0)$ and $z=x-r_i(x)$ this propagates a
tangent lower bound from $r_i$ to $r_{i+1}$. For nonnegative nonincreasing factors
$u,v$ use
\[
 u(x)v(x)\ge u(x_0)v(x)+v(x_0)u(x)-u(x_0)v(x_0).
\]
Thus the property propagates to $h_j$ and then to the product by Lemma~\ref{lem:derivative}.

Let $T_j$ be the tangent to $G_j$ at $a=9/4$. The table gives strict lower bounds on
$\min(T_j(2),T_j(a))$, enough since $\sqrt5<a$.
\[
\begin{array}{c|cccc}
 n&4\le n\le6&7&8\le n\le9&n\ge10\\ \hline
 j&1&2&3&5\\
 \text{lower bound}&3.31&3.60&3.83&4
\end{array}
\]
The entries follow by updating
$r'_{i+1}=(r'_i-1)r_{i+1}^2$ and
$h'_{i+1}=r'_{i+1}(1+h_i)+r_{i+1}h'_i$
from zero at $a$. For example $T_1(2)=14003/4225$.
In each column $j\le n-d-1$ and the bound exceeds the proposed minimum or equals four.

\smallskip
\noindent\emph{Higher degrees.}
For $d\ge9$, $S\ge1+\lambda\ge4$. For $d=7,8$ take $a=2.676,2.85$, respectively. In
each case $a<(d-1)/a+r_2(a)$, so $\lambda>a$ by monotonicity. Thus $S\ge
F_{n-d}(\lambda)>F_{n-d}(a)$ by~\eqref{eq:slope}. Substitution in the recursions gives
\[
 F_{n-d}(a)>F_{n-6}(b)\quad(d+2\le n\le11),\qquad F_{12-d}(a)>4.
\]
The last bound persists since $g_j=r_j h_{j-1}$ increases in $j$.

\smallskip
\noindent\emph{Lower degrees above the cutoff.}
Take $d\le5$, $\lambda>\sqrt5$. For $n\le6$ use $S\ge1+\lambda$. Otherwise $S\ge
F_{n-5}(\lambda)$. At $x_0=2.23<\sqrt5$, the tangents for $F_2,F_3$ have positive slope
and take values greater than $3.45,3.646$, respectively. These cover $n=7,8$.

It remains to prove
\begin{equation}\label{eq:step}
      F_{m+1}(x)>F_m(b)\qquad(m\ge3,\ x\ge\sqrt5),
\end{equation}
which applies with $m=n-6$. For $x\ge b$ use~\eqref{eq:slope} and the strict increase
in length. Otherwise write $t=2q-1$, so $0<t<1/4$. By Lemmas~\ref{lem:paths}
and~\ref{lem:limit},
\[
 D_j=F_\infty(x)-F_j(x)
 =\frac{(1+q)q^{j+1}}{(1-q)(1+q^{j+1})}
   -\frac{(1-q^2)q^{2j+1}}{1-q^{2j+2}} .
\]
Putting $y=2^{-m}\le1/8$ at $b$ gives
\[
 2^m(4-F_m(b))-\frac43=\frac{4-27y+8y^2}{24(1-y^2/4)}>0.
\]
At $x$ use $q(1-q)\le1/4$ and $D_{m+1}\le(1+q)q^{m+2}/(1-q)$. Then
\[
 2^m(4-F_{m+1}(x))\le
 \mathcal B_m(t):=\frac{(3+t)(1+t)^{m+2}}{4(1-t)}-4\cdot2^mt^2.
\]
We show $\mathcal B_m(t)<4/3$ by induction. At $m=3$,
\begin{align*}
 12(1-t)(4/3-\mathcal B_3(t))
 &=7-64t+279t^2-504t^3-75t^4-24t^5-3t^6\\
 &\ge 7-64t+279t^2-525t^3\ge15/64 .
\end{align*}
For the last inequality substitute $u=1/4-t$. The cubic becomes
$15/64+u(525u^2-459u/4+367/16)$ with a positive quadratic.

Only a step with $\mathcal B_{m+1}(t)\ge \mathcal B_m(t)$ needs attention. Subtracting gives
\[
 t\le\frac{(3+t)(1+t)^2}{16(1-t)}\left(\frac{1+t}2\right)^m .
\]
Substitution of $1/4$ on the right gives $t<1/9$. Substitution of $1/9$ then yields
$t\le(175/648)(5/9)^m$. Hence $(m+3)t<1/3$, since the resulting bound decreases from
$m=3$. By $(1+t)^k\le1/(1-kt)$ when $kt<1$,
\[
 \mathcal B_{m+1}(t)\le \frac{7/8}{1-(m+3)t}<21/16<4/3.
\]
This proves~\eqref{eq:step}.
\end{proof}

\subsection{Attainment and uniqueness}
\begin{theorem}\label{thm:main}
The bounds on $S$ in the main theorem are sharp, with the stated equality cases.
\end{theorem}
\begin{proof}
A full first layer gives $S\ge1+\sqrt{n-1}$, with equality only on a star by
Lemma~\ref{lem:root}. The star achieves equality with leaf weights $1/\sqrt{n-1}$.
Lemma~\ref{lem:exclude} and its comparison at order nine leave only $d=6$ and $L\ge2$.
Here Lemmas~\ref{lem:costs} and~\ref{lem:six} give $S\ge F_L(\mu_L)$. When $n=8$ this
exceeds the star bound, since Lemma~\ref{lem:derivative} gives
\[
 F_2(\mu_2)>1+2.48+\frac{1}{b^2-1}>3.646>1+\sqrt7.
\]

For $n\ge9$ equality forces $\lambda=\mu_L$, hence equality in the first-layer
estimate. Strict merging in Lemmas~\ref{lem:merge} and~\ref{lem:paths} permits only one
nontrivial branch. By Lemma~\ref{lem:tree} it is a path, and~\eqref{eq:vertex} excludes
every extra edge. Conversely give each leaf at the root weight $1/\mu_L$. Starting at
the root, multiply successively by $r_L,r_{L-1},\ldots,r_1$ at $\mu_L$ along the
handle. These ratios are in $(0,1)$ and the root equation holds by definition. The
resulting positive eigenvector has a unique peak at $o$ and total weight $F_L(\mu_L)$.
Lemma~\ref{lem:perron} ensures uniqueness up to scale. Lemma~\ref{lem:convergence}
gives the limiting share.
\end{proof}

\section{Proof of Theorem~\ref{ext:stability}. Near equality}

The optimization at a fixed order does not tell us where a competitor can differ from a
broom. We first locate the spectral radius. We then show that a long path must start at
the peak and that a fork on this path would force a positive excess over four.

\subsection{The spectral radius}
\begin{lemma}\label{lem:radius}
If $S\le4.001$ and $n-d-1\ge10$ then
\begin{equation}\label{eq:square}
  (\lambda-5/2)^2\le16\bigl(S-4+4(2/3)^{n-d}\bigr).
\end{equation}
In particular, along any sequence with $n\to\infty$ and $S\to4$ one has $\lambda\to5/2$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:costs} and~\ref{lem:derivative}, if $\max(2,\lambda)\le a$ then
$S\ge1+\lambda+r_2(a)h_{10}(a)$. Apply this to $\lambda$ in the successive intervals
$(0,2]$, $(2,11/5]$, $(11/5,9/4]$, using each right endpoint as $a$. Substitution of
the left endpoint for $\lambda$ in the bound gives respectively $13/3$,
$6777373/1691616$ and $2000288/493285$, all above $4.001$. Thus $\lambda>9/4>\sqrt5$.

At $\lambda=q+1/q$ we have $1/4\le q\le2/3$ since $1+\lambda\le S\le4.001$. Use the
strong bound and Lemmas~\ref{lem:paths} and~\ref{lem:limit}. The deficit from the ray
is bounded by
\[
 g_\infty-g_L\le \frac{q}{1-q}-h_L
   \le \frac{(1+q)q^{L+1}}{1-q}\le4(2/3)^L.
\]
Since $\lambda-5/2=(2q-1)(q-2)/(2q)$, its square is at most $16(F_\infty-4)$. This
gives~\eqref{eq:square}. For the limit, $d\le\lambda^2$ stays bounded.
\end{proof}

\subsection{What passes along a path}
Call $o=p_0,p_1,\ldots,p_i$ a \emph{prefix} if $o$ has just $p_1$ and five leaves as
neighbours, the vertices are distinct and each internal $p_j$ has just its predecessor
and successor as neighbours. We take $i\ge2$. Let $v_j=w_{p_j}$ and let $H_j$ be the
mass left after removing the five leaves and $p_0,\ldots,p_{j-1}$. Thus $H_j$ includes
$v_j$. Set $x=\lambda=q+1/q>2$, $0<q<1$, and put
\[
 E_j=(x-2)H_j+v_j-v_{j-1},\qquad D_j=v_j-qv_{j-1}.
\]
For $1\le j<i$ we have $v_{j-1}+v_{j+1}=xv_j$ and $H_{j+1}=H_j-v_j$. Consequently $E_j$
stays constant and $D_j=qD_{j+1}$. In particular,
\begin{align}
 D_1&=x-5/x-q=q^{i-1}D_i,\label{eq:decay}\\
 (x-2)(S-F_\infty(x))&=E_i-(x-1)D_1.\label{eq:conserve}
\end{align}
For the second identity, substitute $v_0=1$, $v_1=x-5/x$ and $H_1=S-1-5/x$.
Equivalently, subtract the contribution of a ray with successive weights $q^j$.

\begin{lemma}\label{lem:fork}
Suppose $|x-5/2|<0.001$ and $p_i$ has at least two neighbours besides $p_{i-1}$. Then $S>4+v_i/16$.
\end{lemma}
\begin{proof}
Write $y=v_i$ and $z=v_{i-1}$. The additional neighbours lie outside the prefix and the
five leaves. Each weighs at least $y/x>0.399y$, giving $H_i\ge1.798y$ and $z\le1.703y$.
Also $0.49<q<0.51$, so $D_i>0$ and $(x-1)q^{i-1}<0.77$. By~\eqref{eq:decay},
\eqref{eq:conserve} and Lemma~\ref{lem:limit},
\begin{align*}
 (x-2)(S-4)
 &\ge 0.499(1.798)y+y-z-0.77(y-0.49z)\\
 &\ge 0.0667439y>(x-2)y/16.
\end{align*}
\end{proof}

\subsection{The neighbours of the peak}
\begin{theorem}\label{thm:stability}
For $n\ge12$, $S\le4.001$ and $|\lambda-5/2|<0.001$, a prefix of length two starts at
$o$. If $n\to\infty$ and $S\to4$, the prefix extends to every fixed length and the
weights converge in absolute sum as in Theorem~\ref{ext:stability}.
\end{theorem}
\begin{proof}
Set $x=\lambda$. Lemma~\ref{lem:root} gives $d\le6$. Hence at least five vertices lie
at distance two or more from $o$ and together weigh $S-1-x\le0.502$. Call this set $U$.

Every vertex of weight $y$ at distance two has $xy\ge(1+y)/x$, so
$y\ge1/(x^2-1)>0.189$. Some vertex therefore has distance at least three. Take a
shortest path $o,u,v,t$ to distance three. Writing $y=w_v$, we have $w_u\ge(1+y)/x$,
$w_t\ge y/x$ and $xy\ge w_u+w_t$. Thus $y\ge1/(x^2-2)>0.233$. Another vertex at
distance two would force mass greater than $0.233(1+0.399)+0.189>0.502$ in $U$. A
second neighbour of $v$ in the first layer would force $xy\ge2(1+y)/x$, again too much
even counting just $v,t$. Thus $uv$ is the sole edge from the first layer into $U$.

We have $w_u>0.49$. In the rooted spanning tree every vertex of $U$ descends from $u$.
Lemmas~\ref{lem:tree} and~\ref{lem:derivative} give
\[
 0.502\ge w_u h_{|U|}(x)\ge w_u h_5(2.501)>0.95 w_u.
\]
So $w_u<0.53$. A first-layer neighbour of $u$ would force $w_u\ge(1+0.399)/x>0.53$.

The other root neighbours have total weight in $[1.96,2.02]$. They induce a matching
and isolated vertices. Indeed, if one of weight $a$ has two neighbours among them then
$x^2a\ge x+2(1+a)$, impossible for $a\le1$. A matched pair weighs
$2/(x-1)\in[1.33,1.34]$. This would leave mass in $[0.62,0.69]$ for the remaining
neighbours. Each weighs at least $0.399$, so there could be only one, necessarily a
leaf of weight $1/x<0.401$. Thus all these neighbours are leaves, and the mass interval
forces exactly five. This proves the prefix assertion.

For the limit apply Lemma~\ref{lem:radius}. Continue the prefix as long as the last
vertex has a unique neighbour besides its predecessor. Such a neighbour is new because
all earlier neighbour sets are prescribed. By connectivity the path ends at a leaf only
if the graph is a broom. Otherwise it reaches a first fork at some $i$, where
Lemma~\ref{lem:fork} gives $S-4>v_i/16\ge0.399^i/16$. Along the sequence any such $i$
must tend to infinity.

For fixed $R$, eventually the prefix extends through $R+1$. Each leaf weight tends to
$2/5$. The equations $v_0=1$, $v_1=x-5/x$, $v_{j+2}=xv_{j+1}-v_j$ give $v_j\to2^{-j}$
at each fixed depth. The mass beyond depth $R$ tends to
$4-2-\sum_{j=0}^R 2^{-j}=2^{-R}$.
Including the tail of the infinite broom, the limiting error at this truncation is
$2^{1-R}$. Take $R$ arbitrarily large.
\end{proof}

\begin{theorem}\label{thm:rigidity}
For every sufficiently large order, $S\le4$ forces $B_{n-6}$ rooted at $o$, and conversely.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:main} and Lemmas~\ref{lem:six} and~\ref{lem:convergence}, the broom
has mass below four and its mass tends to four. Thus on any sequence with $S\le4$ and
$n\to\infty$ we have $S\to4$. Theorem~\ref{thm:stability} gives the prefix, and
Lemma~\ref{lem:fork} rules out a first fork. This proves Theorem~\ref{ext:stability}.
\end{proof}

\section{Proof of Theorem~\ref{ext:second}. The best competing branch}

A late fork can have very little weight. We must distinguish the cost of ending a path
in two leaves from the cost of branching even one step earlier.

\begin{lemma}\label{lem:forkshape}
For each $i\ge2$, the tree $T_i$ has order $i+8$ and its unique peak is $o$.
\end{lemma}
\begin{proof}
Take $p_0,\ldots,p_i$ in order and attach five leaves at $p_0$ and two at $p_i$. By
Lemma~\ref{lem:perron} it has a positive eigenvector. At $p_0$ each neighbour weighs at
least $w_{p_0}/\lambda$, so $\lambda^2\ge6$. No vertex of degree at most two can
maximize the weights since $\lambda>2$. At $p_i$ the equation gives
$w_{p_{i-1}}=(\lambda-2/\lambda)w_{p_i}>w_{p_i}$.
\end{proof}

\subsection{The terminal pair}
Let $y=v_i$ and $z=v_{i-1}$ at any first fork. The notation of~\eqref{eq:decay} gives
\begin{equation}\label{eq:terminal}
 (1-q^2)(y-q^i)=(1-q^{2i})D_i.
\end{equation}
Indeed $y=q^i+\sum_{j=1}^i q^{i-j}D_j$ and $D_j=q^{i-j}D_i$. At a fork $z+2y/x\le xy$, whence
\[
 D_i\ge (1-q(x-2/x))y=\frac{q^2(1-q^2)}{1+q^2}y>0.
\]
It follows from~\eqref{eq:decay} that
\begin{equation}\label{eq:small}
 D_1=\frac{(1-2q)(1+2q)}{q(1+q^2)}>0,\qquad
 0<1-2q\le D_1\le 2^{1-i}y.
\end{equation}
In particular $q<1/2$, $x>5/2$ and $y\ge q^i$. We use these facts only for prefixes
with $x>2$, which holds since the root has degree six.

\begin{lemma}\label{lem:forkcost}
For $i\ge2$ the forked broom satisfies
\[
 \tfrac12-(i+6)2^{1-i}\le 2^i\bigl(S(T_i)-4\bigr)<\tfrac12.
\]
\end{lemma}
\begin{proof}
On $T_i$ the relations $z+2y/x=xy$ and $H_i=y+2y/x$ give
\[
 E_i=(x-2)y/x,\qquad
 y=\frac{(1+q^2)q^i}{1+q^{2i+2}},\qquad
 \frac yx=\frac{q^{i+1}}{1+q^{2i+2}}.
\]
The formula for $y$ follows from~\eqref{eq:terminal}. By Lemma~\ref{lem:limit} and~\eqref{eq:small},
\[
 0\le F_\infty(x)-4\le D_1,
\]
since $(1-2q)(1+q^2)\le(1+2q)(1-q)$. Thus~\eqref{eq:conserve} and $1<(x-1)/(x-2)<3$ give
\[
 y/x-3\cdot2^{1-i}y\le S(T_i)-4<y/x.
\]
Here $2^iy\le5/4$ and $2^iy/x\le1/2$. For the lower estimate put $a=2^{1-i}$.
By~\eqref{eq:small} and $y\le1$,
\[
 2^i y/x=\frac{(2q)^{i+1}}{2(1+q^{2i+2})}
 \ge \tfrac12-\tfrac12(i+1)a-\tfrac12a .
\]
Indeed $(2q)^{i+1}\ge1-(i+1)a$ and division by $1+q^{2i+2}$ reduces a number in $[0,1]$
by at most $a$. The lower estimate follows.
\end{proof}

\subsection{All other forks}
\begin{lemma}\label{lem:otherfork}
Suppose the first fork is at $i\ge12$ and $|x-5/2|<0.001$. Unless the graph is the
rooted $T_{n-8}$, we have $2^n(S-4)>128$.
\end{lemma}
\begin{proof}
Select two forward neighbours at the fork and let $u$ be their combined weight.
By~\eqref{eq:terminal} and~\eqref{eq:small},
\[
 2^iy\ge(2q)^i\ge1-i2^{1-i}\ge0.99.
\]
We have $H_i\ge y+u$ and $z+u\le xy$. Substituting in~\eqref{eq:conserve}, using
Lemma~\ref{lem:limit} and $(x-1)D_1\le1.501\cdot 2^{1-i}y<0.001y$, gives
\[
 (x-2)(S-4)\ge (x-1)u-1.001y.
\]
Each selected neighbour weighs at least $0.399y$. As $2.5<x<2.501$, this yields
$S-4>3y/8$. If $n\ge i+9$ then
$2^n(S-4)>512(0.99)3/8>128$.

The prefix, the root leaves and the selected neighbours already occupy $i+8$ vertices.
At equality in this count, a different graph requires at least one selected neighbour
to have an additional neighbour. If its weight is $a$, then $xa\ge y+0.399a$, so
$a>0.47y$. Hence $u\ge0.869y$ and $S-4>9y/16$. This gives $2^n(S-4)>256(0.99)9/16>128$.
\end{proof}

\begin{theorem}\label{thm:second}
For $n\ge64$, among all graphs other than the optimal broom, $T_{n-8}$ uniquely
minimizes $S$. Its cost lies in the interval of Theorem~\ref{ext:second}, which
contains no other shape.
\end{theorem}
\begin{proof}
Consider any graph with $S\le4+128\cdot2^{-n}$. By Lemma~\ref{lem:root},
$d\le\lambda^2\le16$. To see explicitly that we are in the stability range,
use~\eqref{eq:square}, obtained from the path estimates of Lemmas~\ref{lem:paths},
\ref{lem:costs} and~\ref{lem:derivative} and the ray identity of Lemma~\ref{lem:limit}.
It gives
\[
 |\lambda-5/2|^2\le16\bigl(128\cdot2^{-64}+4(2/3)^{48}\bigr)<10^{-6}.
\]
The first-layer argument using Lemma~\ref{lem:tree} therefore gives a prefix through
depth two. If the path continues to a leaf, the graph is the optimal broom, of mass
below four by Theorem~\ref{thm:main} and Lemmas~\ref{lem:six}
and~\ref{lem:convergence}. Otherwise a fork occurs. Its depth $i$ is at least twelve
since Lemma~\ref{lem:fork} gives
$S-4>0.399^i/16$ and $0.399^{12}/16>128\cdot2^{-64}$. Lemma~\ref{lem:otherfork} forces
the rooted graph to be $T_{n-8}$.

Conversely Lemma~\ref{lem:forkcost} puts the forked broom strictly between the two
endpoints. Since the graph exists at each such order and the cost depends only on its
rooted isomorphism type, it realizes the second smallest value. Multiplying the bounds
of that lemma by $2^8$ gives the limiting constant $128$.
\end{proof}

\section{Discussion}

\subsection{Mathematical implications and limitations}
For a peak of weight one, the largest sum of deficits is $n-4+o(1)$. This is the
denominator in Ruhnau's centralization index. The optimal vertex keeps just over a
quarter of the total centrality for arbitrarily large networks, even though its degree
stays six. In the limit the root receives a quarter of the total and its five leaf
neighbours receive half between them. The remaining quarter lies on the ray beyond the
root, with weights halving at each step.

The runner-up approaches the same limiting share from below. Its maximum entry after
sum normalization is $1/4-8\cdot 2^{-n}+o(2^{-n})$ by Theorem~\ref{ext:second}.
Connectivity matters. With nonnegative weights on disconnected graphs an isolated edge
together with isolated vertices gives share $1/2$ at either endpoint.

\subsection{Open questions and promising directions}
What is the least $n_0$ such that $T_{n-8}$ takes second place for every $n\ge n_0$?
The proof at $n\ge64$ uses coarse estimates to force the first neighbourhood. Sharper
tests on that neighbourhood could reduce the remaining finite search. Even the
candidate list can change at small orders. At order ten the star has total weight four,
while the broom lies below four.

The effective order in~\cite{CH} and the reciprocal share here involve opposite ends of
the family $\|w\|_1/\|w\|_p$, $2\le p\le\infty$. For which $p$ does a tree minimize
this ratio among connected graphs of every sufficiently large order? The comparison for
an infinite path suggests testing a fixed rooted graph with a ray attached, but the
finite-order problem requires control of the cost of branching far from the root.

\subsection{AI usage}
AI systems searched the literature, developed the proofs, wrote the manuscript and Lean
code, and performed independent reviews and finite checks. No human verification or
understanding of the proofs is claimed.

\subsection{Lean formalization}
The Lean~4 development~\cite{lean} starts with adjacency eigenvector equations on
finite simple graphs. It proves existence, spectral dominance and uniqueness, the
bounds in both normalizations, their equality cases and attainment. The description of
a broom specifies the full neighbour sets and a partition of the vertices. The proofs
of the comparisons use exact arithmetic, including the tangents and the induction
for~\eqref{eq:step}.

The stability theorem controls absolute errors on a prefix and the mass outside it,
including the missing tail of the infinite broom. The interval test has the explicit
hypothesis $n\ge64$. The comparison between graphs permits different vertex sets of the
same order. To check equality of the costs on two copies of the forked broom, the
formal proof compares successive cross products of the handle weights. Unequal spectral
radii give a strict ordering at one end that the terminal equations reverse. Equal
radii give identical weights by the path recurrence.


\begin{thebibliography}{99}

\bibitem{CH}
P. Csikv\'ari and V. Harangi,
\emph{The least balanced graphs and trees},
\arx{2502.13939v3} (2026).

\bibitem{P}
B. Papendieck and P. Recht,
\emph{On maximal entries in the principal eigenvector of graphs},
Linear Algebra Appl. \textbf{310} (2000), 129--138.
\doi{10.1016/S0024-3795(00)00063-X}.

\bibitem{R}
B. Ruhnau, \emph{Eigenvector-centrality, a node-centrality?},
Social Networks \textbf{22} (2000), 357--365.
\doi{10.1016/S0378-8733(00)00031-9}.

\bibitem{lean}
T.-A. Vu-Le, \emph{Broom}, Lean~4 formalization of the extremal share of eigenvector
centrality (2027).
\par{\raggedright\url{https://github.com/vltanh/network-science-open-questions/tree/25fc7b2165008e4a3e9e5067cef877a7c0c9fce6/answers/packages/ruhnau2000.2-perron/lean}.\par}

\end{thebibliography}
\end{document}